\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=22mm,bottom=22mm,footskip=12mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,enumitem,xcolor}
\usepackage[nopatch=footnote]{microtype}
\definecolor{ink}{HTML}{174C70}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={A Superpolynomial Lower Bound for Secret Sharing},
  pdfauthor={Jarosław Błasiok, Jeffrey Champion, Valerio Cini, Paul Lou, Giulio Malavolta}]{hyperref}
\makeatletter
\let\@cite@ofmt\@firstofone
\renewenvironment{thebibliography}[1]{%
  \par\smallskip{\large\bfseries \refname\par}%
  \fontsize{9.3}{11}\selectfont
  \list{\@biblabel{\@arabic\c@enumiv}}{%
    \settowidth{\labelwidth}{\@biblabel{#1}}%
    \setlength{\labelsep}{10.95pt}%
    \setlength{\leftmargin}{\labelwidth}%
    \addtolength{\leftmargin}{\labelsep}%
    \setlength{\itemsep}{3pt}%
    \setlength{\parsep}{0pt}%
    \usecounter{enumiv}%
    \renewcommand{\theenumiv}{\@arabic\c@enumiv}}%
  \frenchspacing\sloppy
  \clubpenalty=10000 \widowpenalty=10000
}{\endlist}
\makeatother

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newcommand{\leanproof}[2]{%
  \href{https://github.com/valeriocini/superpolynomial-secret-sharing/blob/0afb1629265b2bd8fa0063ff6da7ab46b3b2e037/Words/#1.lean}{\texttt{Secrets.#2}}}
\begin{document}
\begin{center}
  {\LARGE\bfseries A Superpolynomial Lower Bound for Secret Sharing\par}
  \vspace{5pt}
  {\large Jarosław Błasiok\qquad Jeffrey Champion\qquad Valerio Cini\\[3pt]
  Paul Lou\qquad Giulio Malavolta\par}
  \vspace{2pt}
  Bocconi University, Milan, Italy
\end{center}

Beimel~\cite[\S7.1, Question~2]{Beimel11} asked whether some access structures
require superpolynomial shares even for a one-bit secret. We answer yes.
For \(n\) parties, Csirmaz~\cite{Csirmaz97} proved a worst-case lower bound
of \(\Omega(n/\log n)\) on the largest share entropy divided by the secret
entropy. Williamson~\cite{Williamson26} raised this bound to \(\Omega(n)\).

\textbf{Notation.} For \(n\in\mathbb N\), let \([n]=\{1,\ldots,n\}\) and let
\(2^{[n]}\) be the family of subsets of \([n]\). A discrete random variable
takes values in a countable set. Unless indicated otherwise, logarithms have
a fixed base \(b>1\).

\begin{definition}[Entropy]
For jointly distributed discrete random variables \(X,Y\), we define
Shannon entropy~\cite{Shannon48} and conditional entropy by
\begin{align*}
 H(X)&=-\sum_{x\,:\,\Pr[X=x]>0}\Pr[X=x]\log\Pr[X=x],\\
 H(X\mid Y)&=-\sum_{(x,y)\,:\,\Pr[X=x,Y=y]>0}
   \Pr[X=x,Y=y]\log\Pr[X=x\mid Y=y].
\end{align*}
Both lie in \([0,\infty]\). We treat a finite tuple as a single random
variable. If \(Y\) is the empty tuple, then \(H(X\mid Y)=H(X)\).
\end{definition}

\begin{definition}[Access structure]
A monotone access structure on \(n\) parties is a nonempty family
\(\Gamma\subseteq 2^{[n]}\) with \(\varnothing\notin\Gamma\) such that
\(A\in\Gamma\) and \(A\subseteq B\subseteq[n]\) imply \(B\in\Gamma\).
Sets in \(\Gamma\) are authorized. All other subsets of \([n]\) are unauthorized.
\end{definition}

\begin{definition}[Perfect secret-sharing scheme]
Following the entropy formulation in Beimel~\cite[Definition~3]{Beimel11},
a perfect scheme for \(\Gamma\) consists of jointly distributed discrete
random variables \((S,X_1,\ldots,X_n)\), the secret and the shares, with
\(0<H(S)<\infty\). Writing \(X_A=(X_i)_{i\in A}\), we require
\begin{itemize}[nosep,leftmargin=1.7em,topsep=3pt]
  \item \makebox[6.1em][l]{\emph{correctness}}\(H(S\mid X_A)=0\) for every \(A\in\Gamma\),
  \item \makebox[6.1em][l]{\emph{privacy}}\(H(S\mid X_A)=H(S)\) for every \(A\subseteq[n]\) with \(A\notin\Gamma\).
\end{itemize}
A share may have infinite entropy.
\end{definition}

\begin{theorem}
There is a sequence \((\varepsilon_n)_{n\ge1}\) with \(\varepsilon_n\to0\)
such that, for every sufficiently large \(n\), there exists a monotone access
structure \(\Gamma_n\) on \(n\) parties for which every perfect secret-sharing
scheme \((S,X_1,\ldots,X_n)\) for \(\Gamma_n\) satisfies
\[
  \max_{i\in[n]}H(X_i)\ \ge\
  n^{(1/2-\varepsilon_n)\log_2\log_2 n}\,H(S).
\]
\end{theorem}

In particular, for every fixed \(\delta>0\) and all sufficiently large \(n\),
every perfect scheme for the same \(\Gamma_n\) satisfies
\(\max_i H(X_i)\ge n^{(1/2-\delta)\log_2\log_2 n}\,H(S)\).
The ratio is independent of the entropy base.

For a uniform secret on a finite alphabet \(\mathcal S\) and shares in
\(\mathcal X_i\), we have \(H(S)=\log|\mathcal S|\) and
\(H(X_i)\le\log|\mathcal X_i|\). Thus the theorem rules out polynomial
worst-case bounds both for sharing one bit and for the information
ratio with arbitrary secret lengths~\cite[Questions~10.1 and~10.2]{Beimel25}.
Whether an exponential lower bound holds remains open.

\textbf{Formal verification.}
The Lean~4 formalization with Mathlib~\cite{BCCLM26Lean} proves Theorem~1 as\linebreak
\leanproof{Asymptotic}{theorem\_one\_asymptotic} and the fixed-\(\delta\) form as
\leanproof{Theorem}{theorem\_one}. Both proofs use only the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\newpage
\setlength{\parskip}{4pt}
{\large\bfseries Proof idea and related work\par}
\smallskip
\textbf{The entropy gap.}
Beimel~\cite{Beimel23} proved lower bounds on total share size when all minimal
authorized sets have size \(k\). Ours are words selecting one party
from each of \(k\) classes. Any two intersect, so every word \(q\)
has an unauthorized complement. Perfect sharing gives
\[
 H(S\mid X_{[n]\setminus q})-H(S\mid X_q)=H(S).
\]
For all finite-entropy laws, a suitable average of the gap is at most
\(\alpha H(S)+\beta\max_i H(X_i)\). Hence every perfect scheme satisfies
\(\max_i H(X_i)/H(S)\ge(1-\alpha)/\beta\) for \(\beta>0\).

\textbf{Composition and resampling.}
We iterate composition and alphabet reduction so that
\((1-\alpha)/\beta\) grows superpolynomially in \(n\). Khazaei~\cite{Khazaei26}
studied a related approach via reverse substitution. To control the gap we
use Zhang and Yeung's conditional sampling technique~\cite{ZY98}, stated as
the copy lemma by Dougherty, Freiling and Zeger~\cite[Lemma~2]{DFZ11}. The resampling depth grows with \(n\).

\textbf{Earlier entropy bounds.}
Shannon inequalities alone can certify at most \(n\) for the normalized
maximum~\cite{Csirmaz97}. Beimel, Livne and Padró~\cite{BLP08} used the
Zhang--Yeung inequality to improve bounds for Vámos access structures.
Beimel and Orlov~\cite{BO11} showed that even all four- and five-variable
inequalities cannot certify a superlinear bound. For fixed arity,
Martín, Padró and Yang~\cite{MPY16} proved a polynomial ceiling and
Williamson~\cite{Williamson26Arity} a linear one. For separately projected
copy histories of fixed depth, Peng and Wu~\cite[Theorem~1.5]{PW26}
proved a linear ceiling. Mergen~\cite{Mergen26} improved its dependence on depth.

\end{document}